\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={Non-uniqueness in the Lin-Miao-Guo spread conjecture at order 5},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ki}{\mathrm{Ki}}
\newcommand{\ov}[1]{\overline{#1}}

\title{Non-uniqueness in the Lin--Miao--Guo $A_\alpha$-spread conjecture at $n=5$, $\alpha=1/2$}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 1, 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Lin, Miao, and Guo (2020) conjectured that among all connected graphs on $n\ge 5$ vertices, the kite graph $\Ki_{n,n-1}$ uniquely maximizes the $A_\alpha$-spread $S_\alpha(G)$ for every $1/2\le \alpha < 1$, extending the $\alpha=1/2$ signless Laplacian spread conjecture of Oliveira, de Lima, de Abreu, and Kirkland (2010). While Liu (2024) and Liu, Fan, Wang, and Wang confirmed uniqueness for sufficiently large $n$, we show that the equality characterization fails at $n=5$ and $\alpha=1/2$: both $K_5-e$ and the join $K_2\vee\overline{K}_3$ are connected, non-isomorphic to $\Ki_{5,4}$, and attain the same spread $S_{1/2}(G)=\sqrt{33}/2=S_{1/2}(\Ki_{5,4})$. In particular, $K_2\vee\overline{K}_3$ is signless-Laplacian cospectral with $\Ki_{5,4}$, whereas $K_5-e$ has $9$ edges rather than $7$. All extremal eigenvalues are certified by explicit eigenvectors and sum-of-squares decompositions of quadratic forms. The complete refutation of the formal conjecture statement \texttt{SimpleGraph.LinMiaoGuoSpreadConjecture} is verified in Lean~4 on top of the DeepMind Formal Papers library.
\end{abstract}

\section{Introduction}
Let $G=(V,E)$ be a simple undirected graph of order $n=|V|$ with adjacency matrix $A(G)$ and diagonal degree matrix $D(G)$. For a real parameter $\alpha\in[0,1]$, Nikiforov~\cite{nikiforov} introduced the $A_\alpha$-matrix
\[A_\alpha(G) = \alpha D(G) + (1-\alpha) A(G).\]
Since $A_\alpha(G)$ is real symmetric, its eigenvalues are real and may be ordered as $\lambda_1^{(\alpha)}(G)\ge \lambda_2^{(\alpha)}(G)\ge \dots\ge \lambda_n^{(\alpha)}(G)$. The \emph{$A_\alpha$-spread} of $G$ is the spectral diameter
\[S_\alpha(G) = \lambda_1^{(\alpha)}(G) - \lambda_n^{(\alpha)}(G).\]
At $\alpha=1/2$, we have $A_{1/2}(G)=\tfrac{1}{2}Q(G)$, where $Q(G)=D(G)+A(G)$ is the signless Laplacian matrix of $G$, so $S_{1/2}(G)=\tfrac{1}{2}s_Q(G)$, where $s_Q(G)=q_1(G)-q_n(G)$ is the signless Laplacian ($Q$-)spread of $G$.

For $n\ge 2$, the \emph{kite graph} $\Ki_{n,n-1}$ (also denoted $PC_{n,1,1}$ in~\cite{oliveira}) is obtained by attaching a single pendant edge to one vertex of the complete graph $K_{n-1}$. Its signless Laplacian spread is $s_Q(\Ki_{n,n-1})=\sqrt{4n^2-20n+33}$ for $n\ge 4$. Oliveira, de Lima, de Abreu, and Kirkland~\cite[Conjecture~16]{oliveira} conjectured that for every connected graph $G$ on $n\ge 5$ vertices, $s_Q(G)\le \sqrt{4n^2-20n+33}$ with equality if and only if $G\cong \Ki_{n,n-1}$. Lin, Miao, and Guo~\cite{lmg} extended this conjecture to all $1/2\le \alpha<1$ (restated as Conjecture~1.1 in~\cite{lfww}):

\medskip\noindent\textbf{Conjecture 1} (\cite{lmg}, restated in \cite[Conjecture~1.1]{lfww}). \emph{Let $G$ be a connected graph with $n\ge 5$ vertices. If $1/2\le \alpha < 1$, then $S_\alpha(G)\le S_\alpha(\Ki_{n,n-1})$, with equality if and only if $G\cong \Ki_{n,n-1}$.}
\medskip

The order threshold $n\ge 5$ is necessary for the inequality itself: at $n=4$ and $\alpha=1/2$, the diamond graph $K_4-e$ satisfies $S_{1/2}(K_4-e)=\sqrt{5}>\sqrt{17}/2=S_{1/2}(\Ki_{4,3})$~\cite{oliveira,fp}. For sufficiently large $n$, Liu~\cite{liu2024} confirmed the $\alpha=1/2$ case (with uniqueness), and Liu, Fan, Wang, and Wang~\cite[Theorem~1.1]{lfww} confirmed Conjecture~1 for every $1/2\le \alpha<1$ and sufficiently large $n$ in a more general form.

The purpose of this note is to point out that the uniqueness clause of Conjecture~1---and of Conjecture~16 of~\cite{oliveira}---fails at the boundary case $(n,\alpha)=(5,1/2)$, where two connected graphs non-isomorphic to $\Ki_{5,4}$ attain the exact same spread $\sqrt{33}/2$.

\begin{theorem}\label{thm:main}
Let $H_1 = K_5 - e$ (the complete graph on $5$ vertices minus one edge) and let $H_2 = K_2 \vee \ov{K}_3$ (the join of $K_2$ with the edgeless graph on $3$ vertices). Then $\Ki_{5,4}$, $H_1$, and $H_2$ are pairwise non-isomorphic connected graphs on $5$ vertices satisfying
\[S_{1/2}(\Ki_{5,4}) = S_{1/2}(H_1) = S_{1/2}(H_2) = \frac{\sqrt{33}}{2}.\]
Consequently, both $H_1$ and $H_2$ refute the equality characterization in Conjecture~1 of~\cite{lmg,lfww} and Conjecture~16 of~\cite{oliveira} at $n=5$, $\alpha=1/2$.
\end{theorem}

\begin{remark}
Theorem~\ref{thm:main} does not conflict with the asymptotic uniqueness theorems of Liu~\cite{liu2024} and Liu--Fan--Wang--Wang~\cite[Theorem~1.1]{lfww}, which hold for sufficiently large $n$. Moreover, it does not refute the upper bound $S_\alpha(G)\le S_\alpha(\Ki_{n,n-1})$ itself; direct inspection of all connected graphs of order $5$ and $6$ shows that at $\alpha=1/2$ the upper bound holds throughout, with $H_1$ and $H_2$ being the only non-isomorphic maximizers at $n=5$ and $\Ki_{6,5}$ being the unique maximizer at $n=6$. The appearance of $H_2$ reflects the fact that $H_2$ and $\Ki_{5,4}$ are $Q$-cospectral---precisely the $n=5$ exception excluded in the signless Laplacian spectral characterization of $\Ki_{n,n-1}$ by Das and Liu~\cite{dasliu}---whereas $H_1=K_5-e$ has $9$ edges and a shifted spectrum whose diameter nonetheless coincides with $\sqrt{33}$.
\end{remark}

\section{Exact signless Laplacian spreads at order 5}
Throughout this section we set $s = \sqrt{33}$, so $s^2 = 33$ and $27/5 < s < 6$ (since $(27/5)^2 = 729/25 < 33 < 36$). For any real symmetric $5\times 5$ matrix $Q$, a real number $r$ is its maximum (resp.~minimum) eigenvalue if and only if there is a nonzero vector $u\in\mathbb{R}^5$ with $Qu = ru$ and $r\|x\|^2 - x^{\mathsf{T}}Qx \ge 0$ (resp.~$x^{\mathsf{T}}Qx - r\|x\|^2 \ge 0$) for all $x\in\mathbb{R}^5$. We certify all six extremal eigenvalues directly by explicit eigenvectors and sum-of-squares (SOS) decompositions over $\mathbb{R}[x_0,x_1,x_2,x_3,x_4]$ modulo $s^2=33$.

\begin{proposition}\label{prop:kite}
For the kite graph $\Ki_{5,4}$ on $\{0,1,2,3,4\}$ with clique $\{0,1,2,3\}$ and pendant edge $\{0,4\}$, the extremal signless Laplacian eigenvalues are $q_{\max}=(7+s)/2$ and $q_{\min}=(7-s)/2$, so $S_{1/2}(\Ki_{5,4})=s/2=\sqrt{33}/2$.
\end{proposition}
\begin{proof}
The vertex degrees are $(4,3,3,3,1)$ and the quadratic form is
\[x^{\mathsf{T}}Q(\Ki_{5,4})x = 4x_0^2+3(x_1^2+x_2^2+x_3^2)+x_4^2 + 2x_0(x_1+x_2+x_3+x_4) + 2(x_1x_2+x_1x_3+x_2x_3).\]
For either root $r\in\{(7+s)/2,(7-s)/2\}$ of $r^2=7r-4$, consider $u=(r+1,\,r-1,\,r-1,\,r-1,\,r-5)^{\mathsf{T}}$. Since $r+1\ne 0$ (as $s<6$ gives $r>1/2$), we have $u\ne 0$. Direct evaluation gives
\begin{align*}
(Qu)_0 &= 4(r+1)+3(r-1)+(r-5) = 8r-4 = r^2+r = r(r+1),\\
(Qu)_i &= (r+1)+5(r-1) = 6r-4 = r^2-r = r(r-1) \qquad (i\in\{1,2,3\}),\\
(Qu)_4 &= (r+1)+(r-5) = 2r-4 = r^2-5r = r(r-5),
\end{align*}
so $(7\pm s)/2$ are eigenvalues of $Q(\Ki_{5,4})$. Putting $m=(x_1+x_2+x_3)/3$ and expanding modulo $s^2=33$, we verify the exact identities
\begin{align*}
\frac{7+s}{2}\|x\|^2 - x^{\mathsf{T}}Q(\Ki_{5,4})x &= \frac{3+s}{2}\sum_{i=1}^3(x_i-m)^2 + \frac{s-1}{2}\left(x_0 - \frac{3(s+1)}{16}m - \frac{s+1}{16}x_4\right)^2 \\
&\quad + \frac{15s-81}{16}\left(m - \frac{6+s}{3}x_4\right)^2,\\
x^{\mathsf{T}}Q(\Ki_{5,4})x - \frac{7-s}{2}\|x\|^2 &= \frac{s-3}{2}\sum_{i=1}^3(x_i-m)^2 + \frac{s+1}{2}\left(x_0 + \frac{3(s-1)}{16}m + \frac{s-1}{16}x_4\right)^2 \\
&\quad + \frac{15s+81}{16}\left(m + \frac{s-6}{3}x_4\right)^2.
\end{align*}
Because $s>27/5$, every leading coefficient---in particular $(15s-81)/16>0$ and $(s-3)/2>0$---is positive. Thus $q_{\max}=(7+s)/2$, $q_{\min}=(7-s)/2$, and $S_{1/2}(\Ki_{5,4})=\tfrac{1}{2}(q_{\max}-q_{\min})=s/2$.
\end{proof}

\begin{proposition}\label{prop:k5e}
For $H_1 = K_5 - e$ on $\{0,1,2,3,4\}$ with missing edge $\{0,1\}$, the extremal signless Laplacian eigenvalues are $q_{\max}=(9+s)/2$ and $q_{\min}=(9-s)/2$, so $S_{1/2}(H_1)=s/2=\sqrt{33}/2$.
\end{proposition}
\begin{proof}
The vertex degrees are $(3,3,4,4,4)$ and the quadratic form is
\[x^{\mathsf{T}}Q(H_1)x = 3(x_0^2+x_1^2)+4(x_2^2+x_3^2+x_4^2) + 2(x_0+x_1)(x_2+x_3+x_4) + 2(x_2x_3+x_2x_4+x_3x_4).\]
For either root $r\in\{(9+s)/2,(9-s)/2\}$ of $r^2=9r-12$, let $u=(r-6,\,r-6,\,2,\,2,\,2)^{\mathsf{T}}\ne 0$. Then
\begin{align*}
(Qu)_i &= 3(r-6)+6 = 3r-12 = r^2-6r = r(r-6) \qquad (i\in\{0,1\}),\\
(Qu)_j &= 2(r-6)+4\cdot 2+2\cdot 2 = 2r = r\cdot 2 \qquad (j\in\{2,3,4\}),
\end{align*}
so $(9\pm s)/2$ are eigenvalues of $Q(H_1)$. Putting $p=(x_0+x_1)/2$, $d=(x_0-x_1)/2$, and $m=(x_2+x_3+x_4)/3$, expanding modulo $s^2=33$ gives
\begin{align*}
\frac{9+s}{2}\|x\|^2 - x^{\mathsf{T}}Q(H_1)x &= (s+3)d^2 + \frac{s+3}{2}\sum_{j=2}^4(x_j-m)^2 + (s+3)\left(p + \frac{3-s}{4}m\right)^2,\\
x^{\mathsf{T}}Q(H_1)x - \frac{9-s}{2}\|x\|^2 &= (s-3)d^2 + \frac{s-3}{2}\sum_{j=2}^4(x_j-m)^2 + (s-3)\left(p + \frac{3+s}{4}m\right)^2.
\end{align*}
Since $s>5>3$, all coefficients are positive, so $q_{\max}=(9+s)/2$, $q_{\min}=(9-s)/2$, and $S_{1/2}(H_1)=s/2$.
\end{proof}

\begin{proposition}\label{prop:cos7}
For $H_2 = K_2\vee\ov{K}_3$ on $\{0,1,2,3,4\}$ with edge set $\{01,02,03,04,12,13,14\}$, the extremal signless Laplacian eigenvalues are $q_{\max}=(7+s)/2$ and $q_{\min}=(7-s)/2$, so $S_{1/2}(H_2)=s/2=\sqrt{33}/2$.
\end{proposition}
\begin{proof}
The vertex degrees are $(4,4,2,2,2)$ and the quadratic form is
\[x^{\mathsf{T}}Q(H_2)x = 4(x_0^2+x_1^2)+2(x_2^2+x_3^2+x_4^2) + 2x_0x_1 + 2(x_0+x_1)(x_2+x_3+x_4).\]
For either root $r\in\{(7+s)/2,(7-s)/2\}$ of $r^2=7r-4$, let $u=(r-2,\,r-2,\,2,\,2,\,2)^{\mathsf{T}}\ne 0$. Then
\begin{align*}
(Qu)_i &= 5(r-2)+6 = 5r-4 = r^2-2r = r(r-2) \qquad (i\in\{0,1\}),\\
(Qu)_j &= 2(r-2)+2\cdot 2 = 2r = r\cdot 2 \qquad (j\in\{2,3,4\}),
\end{align*}
so $(7\pm s)/2$ are eigenvalues of $Q(H_2)$. With the same variables $p=(x_0+x_1)/2$, $d=(x_0-x_1)/2$, and $m=(x_2+x_3+x_4)/3$, expanding modulo $s^2=33$ gives
\begin{align*}
\frac{7+s}{2}\|x\|^2 - x^{\mathsf{T}}Q(H_2)x &= (s+1)d^2 + \frac{s+3}{2}\sum_{j=2}^4(x_j-m)^2 + (s-3)\left(p - \frac{3+s}{4}m\right)^2,\\
x^{\mathsf{T}}Q(H_2)x - \frac{7-s}{2}\|x\|^2 &= (s-1)d^2 + \frac{s-3}{2}\sum_{j=2}^4(x_j-m)^2 + (s+3)\left(p + \frac{s-3}{4}m\right)^2.
\end{align*}
Since $s>5>3$, all coefficients are positive, so $q_{\max}=(7+s)/2$, $q_{\min}=(7-s)/2$, and $S_{1/2}(H_2)=s/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Vertex $0$ is adjacent to every other vertex in $\Ki_{5,4}$ and $H_2$, and vertex $2$ is adjacent to every other vertex in $H_1$, so all three graphs are connected. Their nonincreasing degree sequences are $(4,3,3,3,1)$ for $\Ki_{5,4}$ ($7$ edges), $(4,4,4,3,3)$ for $H_1$ ($9$ edges), and $(4,4,2,2,2)$ for $H_2$ ($7$ edges). Since graph isomorphisms preserve both the edge count and the vertex degrees, $H_1\not\cong\Ki_{5,4}$ (as $9\ne 7$), $H_2\not\cong\Ki_{5,4}$ (as $H_2$ has no vertex of degree $1$), and $H_1\not\cong H_2$ (as $9\ne 7$). Combining this with Propositions~\ref{prop:kite}--\ref{prop:cos7} yields $S_{1/2}(H_1)=S_{1/2}(H_2)=S_{1/2}(\Ki_{5,4})=\sqrt{33}/2$, refuting the uniqueness statement in Conjecture~1 (at $n=5$, $\alpha=1/2$) and in Conjecture~16 of~\cite{oliveira}.
\end{proof}

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} and Propositions~\ref{prop:kite}--\ref{prop:cos7} are formalized in Lean~4~\cite{lean} with Mathlib~\cite{mathlib} on top of the DeepMind Formal Papers library \path{google-deepmind/formal-papers}~\cite{fp} (commit {\small\texttt{73c76b4ba5589d4214cc55baeacc7d3984d29c86}}), where the conjecture is stated as {\small\texttt{SimpleGraph.LinMiaoGuoSpreadConjecture}} in \path{PaperLib/Combinatorics/SpectralGraph/ConvexAdjSpread.lean}. Our formalization resides in the directory \path{lin-miao-guo-spread} of the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
{\small commit \texttt{2ba1094ff79848a9f99a02c59ad75df3290919df}}
\end{center}
\begin{sloppypar}\noindent
in \path{Proofs/SpMain.lean} (namespace \texttt{Spread}), with axiom verification in \path{Proofs/Check/SpMain.lean}. All six exported theorems depend only on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, \texttt{native\_decide}, or custom axiom:
\end{sloppypar}
{\small
\begin{verbatim}
theorem convexAdjSpread_kiteGraph_five_half :
    (kiteGraph 5).convexAdjSpread (1 / 2) = Real.sqrt 33 / 2

theorem convexAdjSpread_completeGraphMinusEdge_five_half :
    (completeGraphMinusEdge 5).convexAdjSpread (1 / 2) = Real.sqrt 33 / 2

theorem convexAdjSpread_cospectralSeven_five_half :
    cospectralSeven5.convexAdjSpread (1 / 2) = Real.sqrt 33 / 2

theorem not_linMiaoGuoSpreadAt_completeGraphMinusEdge_five_half :
    not ((completeGraphMinusEdge 5).LinMiaoGuoSpreadAt (1 / 2))

theorem not_linMiaoGuoSpreadAt_cospectralSeven_five_half :
    not (cospectralSeven5.LinMiaoGuoSpreadAt (1 / 2))

theorem not_linMiaoGuoSpreadConjecture :
    not SimpleGraph.LinMiaoGuoSpreadConjecture
\end{verbatim}
}
\begin{sloppypar}\noindent
(written above with ASCII \texttt{not} in place of \texttt{$\neg$}). Here \texttt{kiteGraph 5} is $\Ki_{5,4}$, \texttt{completeGraphMinusEdge 5} is $H_1=K_5-e$, and \texttt{cospectralSeven5} is $H_2=K_2\vee\ov{K}_3$.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}